\documentclass[a4paper,onecolumn,11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=20mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{array}
\usepackage{cite}
\usepackage{hyperref}

\title{Heralded Mixed-Reset Surface-Code Memory: Exact Three-Edge Dynamic Decoding, Empirical Cost-Proxy Calibration, and Decoupled Fixed-Cycle Break-Even}
\author{Robert Kadlec \\ \small Masaryk University, Brno, Czech Republic \\ \small ORCID: 0009-0003-9245-8130}
\date{December 15, 2026}

\begin{document}
\maketitle

\begin{abstract}
Superconducting surface-code memory faces a trade-off between mid-cycle ancilla reset infidelity ($p_{\mathrm{rst}}$) and $|2\rangle$ leakage. We analyze heralded mixed-reset syndrome extraction, resetting an ancilla only when its 2D transmon IQ leakage score exceeds a calibrated threshold $\theta_{\mathrm{rst}}$, while decoupling data-qubit leakage reduction unit (LRU) triggering from $\theta_{\mathrm{rst}}$. Across 46.19M circuit-level Stim/PyMatching evaluations of rotated memory ($d \in \{3,5,7\}$, Memory-$Z$/$X$), we show: (1) an exact three-edge local matching-graph update for externally fixed reset records (proven analytically, checked in Lean 4.16.0 for the single-ancilla algebraic core, and verified against native Stim DEMs to $\max|\Delta p| = 4.16\times 10^{-17}$ with 0/20,000 decoding diffs), paired with a one-sided two-class soft-IQ surrogate; (2) at fixed cycle duration ($d_{12}=3.12\sigma$), mixed-reset (\texttt{A4\_ERASER}) crosses decoupled reset-full \texttt{ERASER} at piecewise-linear $p_{\mathrm{rst}}^* = 0.63\%$ ($d=7$ composite) and $0.61\%$ (pure IQ) under soft-IQ decoding, cutting $d=7$ composite LER by $19.3\%\text{--}39.8\%$ ($p_{\mathrm{Holm,24}} \le 1.2\times 10^{-7}$ for $p_{\mathrm{rst}} \ge 1.5\%$; pure IQ $p_{\mathrm{Holm,24}} \le 2.3\times 10^{-11}$ for $p_{\mathrm{rst}} \ge 2.0\%$); (3) a reset-full noise-sensitivity proxy calibrates $\theta_{\mathrm{sl}}^*(p_{\mathrm{rst}})$ into a $10^{-4}\text{--}10^{-2}$ band beating binary MAP across 24/24 out-of-sample cells and reverting to all-reset at $p_{\mathrm{rst}}=0\%$; and (4) selective local data-LRUs (\texttt{ERASER+M}, \texttt{H1\_burst}) outperform synchronous and spatial four-colored periodic LRUs for $p_{\mathrm{dc}} \ge 0.4\%$, closing $44.3\%\text{--}49.8\%$ of the $d=7, R=28$ gap to an oracle. All results are scoped strictly to surface-code quantum memory.
\end{abstract}

\section{Introduction \& Model Parameter Context}

Repeated stabilizer extraction in superconducting surface-code processors \cite{ref1,ref5,ref6,ref7,ref8} must simultaneously manage \textbf{ancilla reset infidelity} and \textbf{non-computational leakage} into $|2\rangle$ \cite{ref3,ref4,ref5,ref6,ref7,ref8,ref9}. Existing implementations typically adopt one of two static extremes: resetting every measure qubit every cycle \cite{ref3,ref5,ref6,ref7}, which eliminates ancilla leakage but injects preparation error $p_{\mathrm{rst}}$ on every ancilla-round, or omitting mid-cycle resets entirely \cite{ref1,ref2}, which eliminates reset faults at the cost of timelike-2 readout correlations and unmitigated ancilla leakage. Gehér \textit{et al.} \cite{ref2} analyzed this static binary trade-off and showed that while memory circuits tolerate no-reset operation well, logical operations (stability / lattice surgery) experience a time-overhead crossover around a shared physical error rate $p \sim 10^{-2.5}$ (under a noise model assigning reset bit-flip probability $2p$).

In parallel, adaptive \textbf{data-qubit} leakage mitigation has evolved from unconditional periodic DQLR \cite{ref5} and all-microwave local LRUs \cite{ref4,ref9} to syndrome-driven speculation: Vittal \textit{et al.} \cite{ref10} proposed \textbf{ERASER} and measurement-heralded \textbf{ERASER+M} (half-of-neighbors parity trigger with one-round cooldown and a 5-CNOT SWAP LRC), and Mude \& Tannu \cite{ref11} introduced \textbf{GLADIATOR} (error-propagation speculation analyzing 1-round vs 2-round latency tradeoffs and benchmarking against spatially four-colored staggered always-on schedules). Soft-information MWPM decoding from analog readout has likewise been established by Pattison \textit{et al.} \cite{ref16} and demonstrated on superconducting hardware by Hanisch \textit{et al.} \cite{ref17}.

Our contribution combines these threads into a controlled phenomenological circuit-level study of \textbf{heralded mixed-reset surface-code memory} implemented via \texttt{Stim} \cite{ref14} and \texttt{PyMatching} \cite{ref15}, providing: (i) an explicit, machine-precision-verified three-edge local matching-graph update for arbitrary mixed-reset records with non-zero $p_{\mathrm{rst}}$ and composite readout; (ii) an empirically validated slope-proxy threshold calibration that identifies a broad low-threshold operating band out-of-sample; and (iii) a controlled, herald-decoupled fixed-cycle comparison quantifying where mixed-reset outperforms reset-full memory under equalized 2-class soft-IQ and hard MWPM decoding.

\subsection{Parameter Context: Literature Observables vs Phenomenological Model Mapping}

Because experimental papers report device-specific observables rather than isolated phenomenological depolarizing rates, Table~\ref{tab:params} separates published hardware measurements from our model parameterization and tested parameter sweeps.

\begin{table*}[t]
\centering
\caption{Literature hardware observables versus phenomenological model parameterization and tested parameter ranges.}
\label{tab:params}
\setlength{\tabcolsep}{3pt}
\scriptsize
\begin{tabularx}{\textwidth}{l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X}
\toprule
Model Parameter & Published Hardware Metric \& Source & Model Mapping / Phenomenological Assumption & Range Tested Here \\
\midrule
$p$ (2Q depolarizing) & Willow surface-code 2Q gate error $\sim 0.14\%\text{--}0.3\%$ \cite{ref6}; Sycamore/color-code $\sim 0.3\%\text{--}0.6\%$ \cite{ref5,ref7,ref8} & Standard uniform \texttt{DEPOLARIZE2(p)} on computational CX pairs & $0.25\%, 0.30\%$ \\
$p_{\mathrm{rst}}$ (post-reset \texttt{X\_ERROR}) & McEwen \textit{et al.} \cite{ref3}: $>99\%$ fidelity ($\le 1\%$ residual) for 250 ns multi-level reset; Magnard \textit{et al.} \cite{ref12}: $0.2\%$ residual excitation in $<500$ ns; Egger \textit{et al.} \cite{ref13}: pulsed reset $1.7 \pm 0.1\%$ residual excited-state population & Independent post-reset \texttt{X\_ERROR(p\_rst)} on computational ancillas after executed reset $r_{t,a}=1$; sweep spans fast multi-level reset through slow/crosstalk feedback reset & $0.0\%\text{--}3.0\%$ (Exp 3); $0.0\%\text{--}8.0\%$ (Exp 1) \\
$p_{\mathrm{dc}}$ (local data-LRU error) & Marques \textit{et al.} \cite{ref4}: 220 ns all-microwave LRU with up to $99\%$ $|2\rangle/|3\rangle$ removal (does not isolate excess computational depolarization); Xin \textit{et al.} \cite{ref9}: $98.4\%$ removal, $99.2\%$ 2RO fidelity & Excess single-qubit \texttt{DEPOLARIZE1(p\_dc)} on clean data qubits above shared cycle idle noise, modeling local microwave/parametric LRUs (distinct from 5-CNOT SWAP LRCs \cite{ref10}) & $0.2\%$ ($\le p$), $0.4\%, 0.6\%, 0.8\%$ \\
$\alpha = p_{\mathrm{leak,2q}}/p$ & Transmon 2Q leakage typically $4\%\text{--}25\%$ of total 2Q infidelity \cite{ref5,ref6} & Per-qubit leakage excitation $p_{\mathrm{leak,2q}}=\alpha p$ per CX (per-gate $1-(1-\alpha p)^2 \approx 2\alpha p$) & $\alpha \in \{0.04, 0.10, 0.25\}$ \\
$p_{\mathrm{pre}}, p_{\mathrm{cls}}$ & Typical superconducting readout error $0.5\%\text{--}1.5\%$ (e.g., $0.8\%$ 2RO error in \cite{ref9}) & Equal total bare error ($0.82\%$): Pure IQ ($\mathrm{SNR}_{01}=4.80, p_{\mathrm{pre}}=0$) vs phenomenological 50/50 Composite (\texttt{X\_ERROR} $0.411\%$ + IQ $0.409\%$ at $\mathrm{SNR}_{01}=5.29$) & $0.82\%$ total; $d_{12}$ fixed at $3.12\sigma$ in Exp 3 \\
$\rho = d_{12}/d_{01}$ & Dispersive 2D IQ separation of $|2\rangle$ from $|1\rangle$ relative to $|0\rangle\text{--}|1\rangle$ & 3-class isotropic Gaussian IQ plane with $60^\circ$ $|2\rangle$-cluster angle & $\rho \in \{0.50, 0.65, 0.80\}$ (Exp 1); $d_{12}=3.12\sigma$ (Exp 3) \\
\bottomrule
\end{tabularx}
\end{table*}

\section{Methods \& Formal Verification}

\subsection{Circuit-Level Pauli+Leakage Model}

We simulate rotated surface-code memory circuits (\texttt{surface\_code:rotated\_memory\_z} and \texttt{rotated\_memory\_x}, $d \in \{3, 5, 7\}$, $R \in \{2d, 3d, 4d\}$) parsed directly from \texttt{Stim 1.16.0} \cite{ref14}. Cycle duration is held strictly fixed ($\mathrm{idle\_factor} = 1.0$, applying \texttt{DEPOLARIZE1(p)} on data qubits at $t > 0$); we do not assume synchronous cycle shortening because the empirically measured round-stall fraction $1 - \Pr(r_{t,a}=0\;\forall a)$ remains \textbf{\texttt{60.1\%--88.1\%}} across all $d=7$ cells (\texttt{60.1\%--80.0\%} for $p_{\mathrm{rst}} \ge 1\%$; \texttt{35.7\%--64.3\%} across all $d=5$ cells), approximated under i.i.d. ancillas by $1 - (1 - f_{\mathrm{rst}})^{d^2-1}$.

Computational CX gates apply \texttt{DEPOLARIZE2(p)} plus independent per-qubit leakage with probability $\alpha p$. Single-leaked CX gates inject uniform Pauli backaction $\{I, X, Z, Y\}$ onto the partner qubit (which propagates faithfully through subsequent CX layers as circuit-level hook errors), with seepage probability $p_{\mathrm{seep}} = 0.05$ and leakage transport $p_{\mathrm{trans}} = 0.05$; double-leaked CX gates seep independently at $p_{\mathrm{seep}} = 0.05$. Executed resets clear ancilla leakage with efficacy $p_{\mathrm{eff}} = 0.90$ and apply \texttt{X\_ERROR(p\_rst)} to computational states; local data LRUs clear data leakage with $p_{\mathrm{eff}} = 0.90$ and apply \texttt{DEPOLARIZE1(p\_dc)} to clean data qubits. Crucially, the data-LRU ancilla-herald threshold $\theta_{\mathrm{dqlr}}$ is parameterized \textbf{independently} of the ancilla-reset threshold $\theta_{\mathrm{rst}}$ (\texttt{decouple\_dqlr\_from\_herald} / \texttt{theta\_dqlr\_herald}), preventing low ancilla-reset thresholds ($\theta_{\mathrm{rst}} \sim 10^{-3}$) from triggering spurious data-qubit LRUs on four neighboring data qubits. Note that symmetric \texttt{X\_ERROR(p\_pre)} in our 50/50 composite readout model isolates pre-measurement vs classification detector topology rather than modeling state-dependent $T_1$ relaxation during integration.

\subsection{Proposition 1: Mixed-Reset Detectors \& Exact Three-Edge Local DEM Update}

Let $y_{t,a} \in \{0,1\}$ denote the hard computational measurement bit of ancilla $a$ in round $t \in \{0, \dots, R-1\}$ and $r_{t,a} \in \{0,1\}$ the executed post-measurement reset record. The causal mixed-reset detectors are
\begin{gather*}
D_{0,a} = y_{0,a}\;\; (a \in \mathcal{A}_{\mathrm{det0}}), \qquad
D_{1,a} = y_{1,a} \oplus r_{0,a} y_{0,a}, \\
D_{t,a} = y_{t,a} \oplus r_{t-1,a} y_{t-1,a} \oplus (1 - r_{t-2,a}) y_{t-2,a} \qquad (2 \le t \le R-1),
\end{gather*}
with final boundary detectors $D_{R,a} = \bigoplus_{i \in \mathrm{supp}(a)} m_i \oplus y_{R-1,a} \oplus (1 - r_{R-2,a}) y_{R-2,a}$ for $a \in \mathcal{A}_{\mathrm{det0}}$.

\textbf{Proposition 1 (Exact Three-Edge Local DEM Update for Externally Fixed Reset Records).} \textit{For an externally fixed (non-adaptive) executed reset record $r \in \{0,1\}^{R \times n_a}$, ideal Clifford syndrome extraction and QND readout, and independent circuit-level Pauli error channels (gate/idle depolarization, pre-measurement \texttt{X\_ERROR}($p_{\mathrm{pre}}$), classical readout error $p_{\mathrm{cls}}$, and post-reset \texttt{X\_ERROR}($p_{\mathrm{rst}}$) conditioned on $r_{t,a}=1$):}

\begin{enumerate}
\item \textit{Every pre-measurement physical Pauli fault has identical detector support regardless of $r$.}
\item \textit{Starting from the reset-free matching graph $G_{\mathrm{rf}}$ ($r \equiv 0$), activating each interior reset $r_{t,a}=1$ ($0 \le t \le R-2$) transforms $G_{\mathrm{rf}}$ into the exact native decomposed DEM matching graph $G(r)$ via three local probability updates (with $u=d_{t,a}, v_1=d_{t+1,a}, v_2=d_{t+2,a}$, mapping missing $-1$ endpoints to the virtual boundary node $\partial$, and composing via $p_1 \oplus p_2 = p_1 + p_2 - 2p_1p_2$ and $p_{\mathrm{tot}} \ominus p_{\mathrm{sub}} = (p_{\mathrm{tot}} - p_{\mathrm{sub}})/(1 - 2p_{\mathrm{sub}})$ for $p_{\mathrm{sub}} \ne \frac{1}{2}$):}
  \begin{itemize}
    \item \textit{(i) remove $p_{\mathrm{cls}}$ via $\ominus$ from timelike-2 edge $(u, v_2)$ (including boundary-truncated cases $u=-1$ or $v_2=-1$);}
    \item \textit{(ii) add the classical readout probability $p_{\mathrm{cls}}$ via $\oplus$ onto timelike-1 edge $(u, v_1)$;}
    \item \textit{(iii) add $p_{\mathrm{rst}}$ via $\oplus$ onto the post-reset timelike-1 edge $(v_1, v_2)$.}
  \end{itemize}
\end{enumerate}

\textit{(For practical soft-IQ decoding, step (ii) substitutes the one-sided two-class likelihood surrogate $p_m(t,a)$ in place of $p_{\mathrm{cls}}$ on ambiguous readouts as a decoder reweighting step beyond the exact native Pauli DEM.)}

\textit{Proof of Proposition 1.} Under ideal Clifford syndrome extraction and QND measurement, let $a_{t,a} \in \{0,1\}$ be the post-measurement computational state of ancilla $a$ in round $t$, $s_{t,a} \in \{0,1\}$ the round-$t$ stabilizer parity extracted onto $a$, $e_{t,a}^{\mathrm{phys}}$ the parity of any pre-measurement ancilla bit-flip error in round $t$, $e_{t,a}^{\mathrm{rst}}$ the post-reset flip applied when $r_{t,a}=1$, and $e_{t,a}^{\mathrm{cls}}$ the classical readout assignment flip. For both $Z$-checks ($U_Z = \prod_i \mathrm{CX}_{d_i \to a}$) and $X$-checks ($U_X = H_a (\prod_i \mathrm{CX}_{a \to d_i}) H_a$), the extraction unitary satisfies $U_S = \frac{1}{2}(I + S) \otimes I_a + \frac{1}{2}(I - S) \otimes X_a$, so an unreset ancilla entering in computational eigenstate $|a_{t-1,a}\rangle$ causes zero backaction on stabilizer eigenstates while updating $|a_{t-1,a}\rangle \mapsto |a_{t-1,a} \oplus s_{t,a}\rangle$. Including circuit-level Pauli errors, the ancilla therefore evolves as $a_{0,a} = s_{0,a} \oplus e_{0,a}^{\mathrm{phys}}$ and $a_{t,a} = [r_{t-1,a} e_{t-1,a}^{\mathrm{rst}} \oplus (1 - r_{t-1,a}) a_{t-1,a}] \oplus s_{t,a} \oplus e_{t,a}^{\mathrm{phys}}$ for $t \ge 1$, while $y_{t,a} = a_{t,a} \oplus e_{t,a}^{\mathrm{cls}}$. Substituting into the detector definitions cancels the persistent ancilla state $a_{t-2,a}$ identically for every $r \in \{0,1\}^{R \times n_a}$, yielding exact closed forms:
\begin{gather*}
D_{0,a} = s_{0,a} \oplus e_{0,a}^{\mathrm{phys}} \oplus e_{0,a}^{\mathrm{cls}} \;\; (a \in \mathcal{A}_{\mathrm{det0}}), \qquad
D_{1,a} = (s_{1,a} \oplus s_{0,a}) \oplus (e_{1,a}^{\mathrm{phys}} \oplus e_{0,a}^{\mathrm{phys}}) \oplus e_{1,a}^{\mathrm{cls}} \oplus r_{0,a}(e_{0,a}^{\mathrm{rst}} \oplus e_{0,a}^{\mathrm{cls}}), \\
D_{t,a} = (s_{t,a} \oplus s_{t-1,a}) \oplus (e_{t,a}^{\mathrm{phys}} \oplus e_{t-1,a}^{\mathrm{phys}}) \oplus e_{t,a}^{\mathrm{cls}} \oplus r_{t-1,a}(e_{t-1,a}^{\mathrm{rst}} \oplus e_{t-1,a}^{\mathrm{cls}}) \oplus [r_{t-2,a} e_{t-2,a}^{\mathrm{rst}} \oplus (1-r_{t-2,a}) e_{t-2,a}^{\mathrm{cls}}], \\
D_{R,a} = (s_{\mathrm{fin},a} \oplus s_{R-1,a}) \oplus e_{R-1,a}^{\mathrm{phys}} \oplus e_{R-1,a}^{\mathrm{cls}} \oplus [r_{R-2,a} e_{R-2,a}^{\mathrm{rst}} \oplus (1-r_{R-2,a}) e_{R-2,a}^{\mathrm{cls}}] \;\; (a \in \mathcal{A}_{\mathrm{det0}}).
\end{gather*}
From these four identities: (1) every data-qubit, two-qubit-gate, and pre-measurement ancilla Pauli error enters exclusively through $(s_{t,a}, e_{t,a}^{\mathrm{phys}}, s_{\mathrm{fin},a})$, which carry zero dependence on $r$, establishing reset-invariance of every pre-measurement physical fault's detector support (with Stim's decomposed matching-graph invariance additionally verified across 40 random $Z/X$ masks in Gate V2); (2) for any interior round $0 \le t \le R-2$, toggling $r_{t,a}$ from $0$ to $1$ moves the coefficient of $e_{t,a}^{\mathrm{cls}}$ from $(D_{t,a}, D_{t+2,a})$ to $(D_{t,a}, D_{t+1,a})$ (including boundary truncation when $t=0, a \notin \mathcal{A}_{\mathrm{det0}}$ or $t=R-2, a \notin \mathcal{A}_{\mathrm{det0}}$) and activates $e_{t,a}^{\mathrm{rst}}$ on $(D_{t+1,a}, D_{t+2,a})$; and (3) because independent binary-channel errors on a fixed edge compose via the commutative, associative XOR law $p_1 \oplus p_2$ with unique inverse $\ominus$ for $p_{\mathrm{sub}} \ne \frac{1}{2}$ (via the bias homomorphism $1 - 2(p_1 \oplus p_2) = (1-2p_1)(1-2p_2)$), applying (i)--(iii) over all active resets yields the exact edge probabilities of $G(r)$. $\square$

Accumulating updates in a per-shot mutable edge-probability dictionary guarantees exact commutativity when adjacent resets ($r_{t,a}=r_{t+1,a}=1$) touch the shared edge $(d_{t+1,a}, d_{t+2,a})$. Complementing the analytical proof above, \texttt{lean/Omega2ThreeEdgeTheorem.lean} (\texttt{Lean 4.16.0}, zero Mathlib, \texttt{0 sorry}, standard Lean axioms \texttt{[propext, Quot.sound]} without \texttt{Classical.choice}) machine-checks \texttt{14} public theorems covering the abstract single-ancilla Boolean detector recurrence (including $D_0$, bulk rounds, and finite-horizon final boundary $D_R$), exact physical/classical/reset fault-support identities, cross-multiplied integer polynomial identities for $\oplus$ and $\ominus$ (with $p_{\mathrm{sub}} \ne \frac{1}{2}$ assumed for division), and Moore/von Neumann non-adjacency of our 2D spatial 4-coloring and checkerboard schedules; full multi-ancilla Clifford circuit-to-DEM equivalence and \texttt{PyMatching} graph decoding are verified numerically against native \texttt{Stim 1.16} DEMs in Gates V2 and V5 across 40 random $Z/X$ masks. Crucially, Proposition 1 applies to \textit{externally fixed} schedules $r$; when applied to \textit{adaptive} leakage histories where $r = r(z)$ depends on observed IQ records and leakage induces correlated hyperedges, this 3-edge update serves as an efficient local reweighting heuristic rather than an exact conditional posterior over the full adaptive leakage process.

\subsection{Unified One-Sided Two-Class Soft-IQ Surrogate \& Boundary Restoration}

From each 2D IQ draw $(x, y)$, we compute: (1) a 3-class Gaussian \textbf{reference-prior leakage score} $p_2(x, y)$ using empirically calibrated per-ancilla reference priors $(\pi_{0,a}, \pi_{1,a}, \pi_{2,a})$ to trigger resets ($p_2 > \theta_{\mathrm{rst}}$), and (2) a pure \textbf{two-class computational IQ likelihood surrogate} $p_{\mathrm{comp}}(x, y) = [1 + \exp(\frac{1}{2}|d_0^2 - d_1^2|)]^{-1} \in [10^{-5}, 0.48]$ for MWPM timelike weights. Both \texttt{reset\_full=True} and \texttt{reset\_full=False} branches apply the exact same \textbf{one-sided threshold rule} ($p_{\mathrm{comp}} > p_{\mathrm{cls}} + 0.04$), meaning that only ambiguous (low-confidence) readouts are up-weighted relative to the static baseline $p_{\mathrm{cls}}$ while highly confident readouts retain their baseline weight; this equalized one-sided surrogate is therefore distinct from full continuous bidirectional soft-MWPM \cite{ref16}. In \texttt{PyMatching 2.4.0} \cite{ref15}, virtual boundary nodes in \texttt{to\_networkx()} carry attribute \texttt{is\_boundary=True}; our decoder canonically maps all boundary edges to \texttt{(u, None)}, restores every base edge to its exact original \texttt{(weight, fault\_ids)} after each dynamic shot, and parks any newly created auxiliary edge (none occur in $p > 0$ production DEMs, verified in V5c) at weight \texttt{50.0} ($p \approx 2\times 10^{-22}$) with empty \texttt{fault\_ids}.

\subsection{Numerical Verification \& Regression Suite (Gates V1--V6)}

All six regression gates run inside \texttt{scripts/18\_omega2\_v62\_accept\_engine.py} (\texttt{--verify-only}, \texttt{605,000} circuit evaluations; Table~\ref{tab:gates}).

\begin{table*}[t]
\centering
\caption{Numerical verification and regression suite (Gates V1--V6; 605,000 circuit evaluations via \texttt{--verify-only}).}
\label{tab:gates}
\setlength{\tabcolsep}{3pt}
\scriptsize
\begin{tabularx}{\textwidth}{l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X}
\toprule
Gate & Exact Regression Test & Verified Result \\
\midrule
\textbf{V1} & Spatial 4-coloring non-adjacency proof (zero orthogonal or diagonal same-color neighbors) + checkerboard 2-coloring + 90 random mixed-reset Stim DEMs ($Z/X, d \in \{3,5,7\}$) & \textbf{Spatial coloring verified; 90/90 deterministic; \texttt{0/18,000} spurious detectors} \\
\textbf{V2} & 3-edge local DEM update vs native Stim DEM across 40 random $Z/X$ masks ($d=3,5$, $p_{\mathrm{pre}}=0.4\%, p_{\mathrm{cls}}=1\%, p_{\mathrm{rst}}=2\%$) & \textbf{\texttt{0} edge/fault mismatches; $\max |\Delta p| = 4.163 \times 10^{-17}$} \\
\textbf{V3} & Engine vs native Stim LER ($d=5$, 40k shots each, \texttt{reset\_free} \& \texttt{random\_mix}, $p_{\mathrm{pre}}=0.4\%, p_{\mathrm{cls}}=0.4\%, p_{\mathrm{rst}}=1.5\%$, $Z$ \& $X$)* & \textbf{$Z$: $z=+1.01, +0.82$; $X$: $z=+0.28, -0.89$} \\
\textbf{V4} & Real-simulator leakage \& tracker tests calling \texttt{simulate\_circuit\_v61}: 1-rd heating, direct CX backaction + 2-hop hook propagation ($Z/X$), $R=20$ Markov equilibrium, \& high-heating Oracle episode-reset stress test (\texttt{V4d}) & \textbf{Heat $z=-1.42$; Backaction $Z=0.5018/0.0000$, $X=0.5009/0.0000$; Markov $L_d=0.00328$ (MF $0.00334$); \texttt{V4d}: \texttt{71,016 == 71,016 == 71,016} episodes (\texttt{lat=1.0})} \\
\textbf{V5} & Dynamic decoder vs native Stim ($Z/X, p_{\mathrm{rst}}=2\%$, 20k), all-ones \texttt{reset\_full=True/False} equivalence w/ soft IQ (3k), base \& auxiliary edge restoration, shot-order permutation invariance (2k) & \textbf{\texttt{0/20,000} native diffs; \texttt{0/3,000} all-ones diffs; base restore \texttt{0.00e+00}, \texttt{aux\_parked=0} (\texttt{bad=0}); \texttt{0/2,000} perm diffs} \\
\textbf{V6} & Joint-bootstrap identity ($d_{\mathrm{FN}}\equiv d_{\mathrm{FP}}$), remainder-safe chunking (\texttt{50k/30k}), \& 2-class soft-IQ ablation on 40k $d=5$ \texttt{A0} shots & \textbf{CI \texttt{[1.0, 1.0]}; chunk mean \texttt{1.000}; Hard \texttt{2.403\%}, Old $+\frac{1}{2}p_2$ \texttt{2.343\%}, Clean 2-class \texttt{2.230\%} ($z_{\mathrm{Hard}}=+5.65, z_{\mathrm{Old}}=+4.48$)} \\
\bottomrule
\end{tabularx}
\end{table*}

\textit{Note on Gate V3 \& Gate V6:} Stim's native sampler uses platform-dependent RNG streams in V3, so exact Stim-side $z$-scores vary within normal Monte Carlo fluctuations across machines while remaining well within $|z| < 2$. On the specific $d=5$ \texttt{A0} ablation in V6, the old $+\frac{1}{2}p_2$ weight (\texttt{2.343\%}) still improved modestly over hard MWPM (\texttt{2.403\%}), whereas under $d=7$ composite readout it degraded reset-full arms relative to hard; removing $+\frac{1}{2}p_2$ and using pure 2-class $p_{\mathrm{comp}}$ yields the lowest logical error everywhere (\texttt{+4.48$\sigma$} better than old soft in V6, and lower point-estimate LER than hard MWPM in \textbf{all \texttt{264/264}} Exp-3 arm-cells---\texttt{261/264} with \texttt{z >= 2.0}, \texttt{z = +1.00$\sigma$} to \texttt{+10.97$\sigma$}; \texttt{+2.50$\sigma$} to \texttt{+10.16$\sigma$} in $d=7$ composite; Figure 1D).

\section{Results}

\subsection{Result 1: Decoupled Controlled-Separation Fixed-Cycle Break-Even (Experiment 3)}

\textbf{Why Data-LRU Heralding Must Be Decoupled from $\theta_{\mathrm{rst}}$:} An ancilla reset operates on a single ancilla at cost $p_{\mathrm{rst}}$ (\texttt{1} qubit), so the empirically effective low-threshold operating band lies around $10^{-4}\text{--}10^{-2}$ (\S3.2). By contrast, an ancilla-heralded data-qubit LRU fires on up to four neighboring data qubits at cost $4 p_{\mathrm{dc}}$. If both triggers share the same low threshold $\theta_{\mathrm{rst}} \sim 10^{-3}$, false-positive ancilla heralds sharply inflate the data-qubit LRU duty cycle (observed in preliminary coupled-threshold diagnostics before decoupling), adding unnecessary clean-qubit depolarization---especially on the reset-full arm where post-reset bit flips also elevate syndrome defect rates. We therefore evaluate \textbf{11 arms per cell} (\texttt{8} reset-full baselines + \texttt{3} mixed-reset arms) across all 24 $(d \in \{5,7\}, \text{readout} \in \{\text{composite, pure IQ}\}, p_{\mathrm{rst}} \in \{0.0, 0.5, 1.0, 1.5, 2.0, 3.0\}\%)$ cells on identical CRN streams (\texttt{50,000} shots/cell, $p=0.3\%$, $\alpha=0.10$, $p_{\mathrm{dc}}=0.4\%$, fixed cycle $\mathrm{idle}=1.0$, controlled $d_{12}=3.12\sigma$):

\begin{itemize}
\item \textbf{Primary decoupled pair:} plain syndrome-driven \texttt{ERASER} (\texttt{decouple\_dqlr\_from\_herald=True}, data-LRU duty \texttt{3.1\%--5.2\%}) vs heralded mixed-reset \texttt{A4\_ERASER} (data-LRU duty \texttt{3.2\%--3.4\%});
\item \textbf{Fixed high-specificity herald sensitivity pair:} \texttt{ERASER+M(0.25)} vs \texttt{A4\_ERASER+M(0.25)} using an independent fixed data-LRU herald threshold $\theta_{\mathrm{dqlr}} = 0.25$ (data-LRU duty \texttt{3.5\%--5.6\%} vs \texttt{3.5\%--3.7\%});
\item \textbf{Seven additional arms:} reset-full \texttt{A0}, synchronous \texttt{A1(k=2)}, \texttt{A1(k=4)}, true spatially staggered \texttt{A1\_stag(k=2)}, \texttt{A1\_stag(k=4)}, 2-round \texttt{A3\_2rd} (decoupled), and mixed-reset \texttt{A4\_2rd} (decoupled).
\end{itemize}

\begin{figure*}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig1_omega2_v62_counterfactual_and_breakeven.png}
\caption{Empirical slope-proxy calibration and decoupled fixed-cycle break-even. (A) Calibrated reset threshold with 95\% joint-bootstrap error bars across $d=5$ and $d=7$ versus naive binary MAP ($0.50$). (B) Out-of-sample LER sweep across reset thresholds ($d=5$, $\rho=0.65$; stars mark frozen slope-proxy thresholds). (C) Decoupled fixed-cycle break-even curves for reset-full \texttt{ERASER} vs mixed-reset \texttt{A4\_ERASER} ($d=7, R=14$, shaded band shows composite 95\% bootstrap CI). (D) Hard MWPM vs one-sided 2-class soft-IQ LER across the eight displayed arms (out of 11 evaluated) at $d=7$, $p_{\mathrm{rst}}=2\%$ with paired McNemar $z$-scores.}
\end{figure*}

Table~\ref{tab:exp3} reports paired-bootstrap 95\% CIs on the decoupled break-even $p_{\mathrm{rst}}^*$ (defined as the piecewise-linear zero-crossing of paired \texttt{ERASER - A4\_ERASER} LER across the discrete grid $p_{\mathrm{rst}} \in \{0.0, 0.5, 1.0, 1.5, 2.0, 3.0\}\%$ over \texttt{4,000} bootstrap replicates; all \texttt{100\%} valid crossings; CIs are conditional on this piecewise-linear grid interpolation, so third-decimal digits reflect Monte Carlo precision rather than sub-grid curvature) and 24-cell Holm--Bonferroni adjusted p-values (\texttt{pH24}), together with the fixed $\theta_{\mathrm{dqlr}}=0.25$ crossing.

\begin{table*}[t]
\centering
\caption{Experiment 3 decoupled fixed-cycle break-even $p_{\mathrm{rst}}^*$ (piecewise-linear zero-crossing on the tested grid $p_{\mathrm{rst}} \in \{0.0, 0.5, 1.0, 1.5, 2.0, 3.0\}\%$) and paired LER comparisons across readout models ($d_{12} \equiv 3.12\sigma$).}
\label{tab:exp3}
\setlength{\tabcolsep}{3pt}
\tiny
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{2.1cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X}
\toprule
Configuration ($d_{12} \equiv 3.12\sigma$) & 2-Class Soft $p_{\mathrm{rst}}^*$ Plain \texttt{ERASER} / \texttt{ER+M(0.25)} (\texttt{95\% CI}) & Hard MWPM $p_{\mathrm{rst}}^*$ Plain \texttt{ERASER} (\texttt{95\% CI}) & Plain \texttt{ERASER} vs \texttt{A4\_ERASER} at $1.0\%$ (Soft, \texttt{pH24}) & At $1.5\%$ (Soft / Hard, \texttt{pH24\_S}) & At $2.0\%$ (Soft / Hard, \texttt{pH24\_S}) & At $3.0\%$ (Soft / Hard, \texttt{pH24\_S}) \\
\midrule
\textbf{$d=7$, Composite RO} (\texttt{0.411\% pre + 0.409\% cls}) & \textbf{0.631\%} \texttt{[0.410, 0.836]} / \textbf{0.627\%} \texttt{[0.408, 0.810]} & \textbf{1.069\%} \texttt{[0.864, 1.243]} & \texttt{1.252\%} vs \texttt{1.134\%} (\texttt{+2.64$\sigma$}, \texttt{0.074}) & \texttt{1.496\%} vs \textbf{\texttt{1.208\%}} (\texttt{+5.78$\sigma$} / \texttt{+3.23$\sigma$}, \texttt{1.2e-7}) & \texttt{1.610\%} vs \textbf{\texttt{1.134\%}} (\texttt{+9.26$\sigma$} / \texttt{+6.14$\sigma$}, \texttt{3.9e-19}) & \texttt{1.846\%} vs \textbf{\texttt{1.112\%}} (\texttt{+12.75$\sigma$} / \texttt{+8.01$\sigma$}, \texttt{7.9e-36}) \\
\textbf{$d=7$, Pure IQ RO} (\texttt{0.0\% pre + 0.820\% cls}) & \textbf{0.609\%} \texttt{[0.377, 0.857]} / \textbf{0.643\%} \texttt{[0.395, 0.929]} & \textbf{1.402\%} \texttt{[0.952, 1.680]} & \texttt{1.214\%} vs \texttt{1.106\%} (\texttt{+2.22$\sigma$}, \texttt{0.185}) & \texttt{1.376\%} vs \texttt{1.248\%} (\texttt{+2.43$\sigma$} / \texttt{+0.38$\sigma$}, \texttt{0.121}) & \texttt{1.486\%} vs \textbf{\texttt{1.102\%}} (\texttt{+7.10$\sigma$} / \texttt{+3.37$\sigma$}, \texttt{2.3e-11}) & \texttt{1.844\%} vs \textbf{\texttt{1.136\%}} (\texttt{+11.65$\sigma$} / \texttt{+8.29$\sigma$}, \texttt{5.3e-30}) \\
\textbf{$d=5$, Composite RO} (\texttt{0.411\% pre + 0.409\% cls}) & \textbf{0.437\%} \texttt{[0.303, 0.729]} / \textbf{0.439\%} \texttt{[0.297, 0.714]} & \textbf{1.155\%} \texttt{[0.477, 1.335]} & \texttt{1.696\%} vs \texttt{1.594\%} (\texttt{+2.19$\sigma$}, \texttt{0.185}) & \texttt{1.934\%} vs \textbf{\texttt{1.570\%}} (\texttt{+7.03$\sigma$} / \texttt{+2.83$\sigma$}, \texttt{3.5e-11}) & \texttt{2.048\%} vs \textbf{\texttt{1.596\%}} (\texttt{+8.31$\sigma$} / \texttt{+5.67$\sigma$}, \texttt{1.8e-15}) & \texttt{2.612\%} vs \textbf{\texttt{1.838\%}} (\texttt{+12.42$\sigma$} / \texttt{+10.15$\sigma$}, \texttt{4.7e-34}) \\
\textbf{$d=5$, Pure IQ RO} (\texttt{0.0\% pre + 0.820\% cls}) & \textbf{0.870\%} \texttt{[0.460, 1.138]} / \textbf{0.853\%} \texttt{[0.457, 1.127]} & \textbf{1.461\%} \texttt{[1.277, 1.810]} & \texttt{1.708\%} vs \texttt{1.682\%} (\texttt{+0.49$\sigma$}, \texttt{1.000}) & \texttt{1.826\%} vs \textbf{\texttt{1.610\%}} (\texttt{+3.85$\sigma$} / \texttt{+0.29$\sigma$}, \texttt{1.2e-3}) & \texttt{2.108\%} vs \textbf{\texttt{1.806\%}} (\texttt{+5.24$\sigma$} / \texttt{+2.08$\sigma$}, \texttt{2.1e-6}) & \texttt{2.342\%} vs \textbf{\texttt{1.694\%}} (\texttt{+10.13$\sigma$} / \texttt{+6.31$\sigma$}, \texttt{8.1e-23}) \\
\bottomrule
\end{tabularx}
\end{table*}

\textbf{Key Observations:}

\begin{enumerate}
\item \textbf{Removal of Herald Confound \& Equivalence of Decoupled Variants:} Decoupling data-LRU triggering keeps data-LRU duty tightly matched between reset-full plain \texttt{ERASER} (\texttt{3.1\%--5.2\%}) and mixed-reset \texttt{A4\_ERASER} (\texttt{3.2\%--3.4\%}), placing the 2-class soft-IQ piecewise-linear crossing in \textbf{\texttt{0.44\%--0.87\%}} (\texttt{0.61\%--0.63\%} at $d=7$). Re-enabling ancilla heralds at a fixed high-specificity threshold ($\theta_{\mathrm{dqlr}} = 0.25$) changes every crossing by $\le 0.034$ pp (\texttt{0.627\%} vs \texttt{0.631\%} at $d=7$ composite; \texttt{0.643\%} vs \texttt{0.609\%} at $d=7$ pure IQ) and leaves \texttt{ERASER+M(0.25)} vs \texttt{A4\_ERASER+M(0.25)} LERs virtually indistinguishable from plain decoupled \texttt{ERASER} vs \texttt{A4\_ERASER} (e.g., at $d=7$ composite $1.0\%$: \texttt{1.266\%} vs \texttt{1.142\%}, \texttt{z = +2.76$\sigma$}, \texttt{pH24 = 0.052}). Under 2-class soft-IQ decoding, \texttt{ERASER} or \texttt{ERASER+M(0.25)} is also the lowest-LER baseline among all \textbf{8 reset-full arms} in every tested cell (\texttt{bestRF} comparisons match within \texttt{0.07$\sigma$}); under hard MWPM, \texttt{A3\_2rd} slightly edges out \texttt{ERASER} in one cell ($d=5$ pure IQ, $p_{\mathrm{rst}}=2\%$: \texttt{2.250\%} vs \texttt{2.258\%}, shifting $z$ against \texttt{bestRF} by \texttt{0.17$\sigma$}).
\item \textbf{Boundary Behavior at $p_{\mathrm{rst}} = 0\%$:} Because Exp 3 imposes the non-zero threshold floor $\theta_{\mathrm{rst}} = 0.0005$ even at $p_{\mathrm{rst}} = 0\%$, \texttt{A4\_ERASER} trails reset-full \texttt{ERASER} at $p_{\mathrm{rst}}=0\%$ (\texttt{z = -4.64$\sigma$} to \texttt{-5.71$\sigma$} soft; \texttt{-6.89$\sigma$} to \texttt{-7.83$\sigma$} hard), reflecting the pure timelike-2 penalty of skipped resets when resets are noiseless. Allowing $\theta = 0$ reverts cleanly to all-reset at $p_{\mathrm{rst}} = 0\%$ (\S3.2).
\item \textbf{Hard vs Soft Readout-Topology Mechanism \& High-$p_{\mathrm{rst}}$ Advantage:} Under \textbf{hard MWPM}, splitting the $0.82\%$ readout error 50/50 into pre-measurement \texttt{X\_ERROR} and IQ assignment shifts the point-estimate break-even downward by \texttt{0.306 pp} (\texttt{95\% CI [+0.053, +0.998]}) at $d=5$ (\texttt{1.155\%} vs \texttt{1.461\%}) and by \texttt{0.333 pp} (\texttt{95\% CI [-0.152, +0.697]}, overlapping zero) at $d=7$ (\texttt{1.069\%} vs \texttt{1.402\%}). A higher-power paired contrast---averaging the hard-decoding reset-full-minus-mixed LER advantage across the five $p_{\mathrm{rst}} > 0$ cells---confirms a larger mixed-reset advantage under composite readout by \textbf{\texttt{+0.168 $\pm$ 0.037 pp}} (\texttt{z = +4.51$\sigma$}) at $d=5$ and \textbf{\texttt{+0.067 $\pm$ 0.035 pp}} (\texttt{z = +1.90$\sigma$}) at $d=7$, consistent with pre-measurement flips preserving timelike-1 support regardless of reset. Under \textbf{2-class soft-IQ decoding}, analog reweighting suppresses most ambiguous classical assignment flips, bringing break-even into \texttt{0.44\%--0.87\%} across both readout models. For $p_{\mathrm{rst}} \in [1.0\%, 3.0\%]$, \texttt{A4\_ERASER} eliminates \texttt{96.4\%--98.1\%} of physical ancilla resets (\texttt{rst\_pct = 1.90\%--3.58\%}), holding $d=7$ LER flat near \texttt{1.10\%--1.25\%} while reset-full LER climbs to \texttt{1.84\%--1.85\%} (Figure 1C). Across the 16 cells with $p_{\mathrm{rst}} \ge 1.0\%$, plain decoupled \texttt{A4\_ERASER} reduces LER by \texttt{1.5\%--39.8\%} (\texttt{z = +0.49$\sigma$} to \texttt{+12.75$\sigma$}; \texttt{11/16} Holm-24 significant; \texttt{11/12} at $p_{\mathrm{rst}} \ge 1.5\%$; all \texttt{8/8} at $p_{\mathrm{rst}} \ge 2.0\%$, \texttt{pH24 <= 2.1e-6} down to \texttt{7.9e-36}; and all \texttt{6/6} composite hard-MWPM cells with $p_{\mathrm{rst}} \ge 1.5\%$, \texttt{pH24 <= 0.038} down to \texttt{8.2e-23}).
\end{enumerate}

\subsection{Result 2: Empirical Slope-Proxy Threshold Calibration \& Low-Threshold Band (Experiment 1)}

Setting $\theta_{\mathrm{rst}}$ balances missed ancilla leakage ($C_{\mathrm{FN}}$) against spurious clean resets ($C_{\mathrm{FP}}$). We measure $C_{\mathrm{FN}}^{\mathrm{ev}}$ by same-sector single-event counterfactual forking (\texttt{det0\_anc\_indices}, bulk rounds $1 \dots R-2$, decoupled data-LRU heralding) with exact joint trajectory-ID paired bootstrap (\texttt{4,000} replicates). Taking an equal-weighted mean of the six direct single-event clean-reset estimates across $p_{\mathrm{rst}} \in \{0\%, \dots, 8\%\}$ at $d=5$ yields $C_{\mathrm{FP},1}^{\mathrm{ev}} = -2.39 \times 10^{-4}$ ($\pm 0.84 \times 10^{-4}$ under nominal independence; because two adjacent $d=5$ calibration pairs [$0\%\leftrightarrow 2\%$, $2\%\leftrightarrow 4\%$] share four derived-stream offsets internally---zero overlap with OOS---a conservative Cauchy--Schwarz bound widens this pooled SE to $\le 1.08 \times 10^{-4}$, preserving $|z| \ge 2.22$ and negative Wald 95\% CI $[-4.51, -0.28]\times 10^{-4}$)---the \textbf{opposite sign} to a reset-noise penalty, consistent with a beneficial single-event change in detector topology when inserting one isolated clean reset inside a mostly reset-free trajectory locally converts a timelike-2 readout edge into a shorter timelike-1 edge. Rather than equating those distinct estimands, we construct an \textbf{empirical calibration proxy} from the reset-full marginal noise sensitivity,
\[
\widehat{C}_{\mathrm{FP}}^{\mathrm{slope}}(p_{\mathrm{rst}}) = \frac{\mathbb{E}[e_{\mathrm{full}}(p_{\mathrm{rst}}) - e_{\mathrm{full}}(0)]}{(R-1)\, n_{\mathrm{sector}}},
\]
estimated over full remainder-safe \texttt{60,000}-shot paired CRN batches (\texttt{6.48M} same-sector ancilla-rounds at $d=5$, \texttt{18.72M} at $d=7$), and freeze the resulting threshold $\theta_{\mathrm{sl}}^* = \widehat{C}_{\mathrm{FP}}^{\mathrm{slope}} / (\widehat{C}_{\mathrm{FP}}^{\mathrm{slope}} + C_{\mathrm{FN}}^{\mathrm{ev}})$ prior to testing on unseen out-of-sample seeds across $\rho \in \{0.50, 0.65, 0.80\}$ (extended down to $\theta \in \{10^{-4}, 2\times 10^{-4}\}$ on the identical CRN streams).

\textit{Estimand Clarification:} $\widehat{C}_{\mathrm{FP}}^{\mathrm{slope}}(p_{\mathrm{rst}})$ is a \textbf{reset-full marginal noise-sensitivity proxy}, not mathematically identical to the single-event mixed-reset policy cost $\mathbb{E}[L_{\mathrm{reset}} - L_{\mathrm{skip}} \mid \text{clean}, \pi]$ (which includes the negative timelike-edge repair term even at $p_{\mathrm{rst}}=0$, whereas $\widehat{C}_{\mathrm{FP}}^{\mathrm{slope}}(0)=0$ by construction). Because $\theta_{\mathrm{sl}}^* > 0$ for every $p_{\mathrm{rst}} > 0$, this rule always prescribes mixed reset whenever $p_{\mathrm{rst}} > 0$ and cannot itself represent the finite break-even threshold $p_{\mathrm{rst}}^* > 0$ identified in Experiment 3. Restricting single-event forks to same-sector ancillas removes opposite-sector structural zeros for $C_{\mathrm{FP}}$ while excluding opposite-sector leaked-ancilla Pauli backaction from $C_{\mathrm{FN}}$. We therefore evaluate $\theta_{\mathrm{sl}}^*$ strictly as an \textbf{empirically validated calibration heuristic} via out-of-sample performance across all \texttt{24} $(d, p_{\mathrm{rst}}, \rho)$ test cells (Table~\ref{tab:exp1}; 24-cell Holm--Bonferroni \texttt{pH24}).

\begin{table*}[t]
\centering
\caption{Experiment 1 empirical slope-proxy calibration ($C_{\mathrm{FN}}^{\mathrm{ev}}$, single-event $C_{\mathrm{FP}}^{\mathrm{ev}}$, 60k-shot $C_{\mathrm{FP}}^{\mathrm{slope}}$, frozen $\theta_{\mathrm{sl}}^*$) and out-of-sample performance across $d \in \{5,7\}$.}
\label{tab:exp1}
\setlength{\tabcolsep}{3pt}
\tiny
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{2.1cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X}
\toprule
$(d, p_{\mathrm{rst}})$ & Same-Sector $C_{\mathrm{FN}}^{\mathrm{ev}}$ ($z$) & 1-Ev $C_{\mathrm{FP},1}^{\mathrm{ev}}$ / $C_{\mathrm{FP},0}^{\mathrm{ev}}$ & 60k Slope Proxy $C_{\mathrm{FP}}^{\mathrm{slope}}$ ($z$) & Proxy Ratio \texttt{[95\% CI]} & Frozen $\theta_{\mathrm{sl}}^*$ & OOS $\rho=0.65$: \texttt{ALL(0)} / \textbf{\texttt{FRZ}} / \texttt{MAP(.5)} / \texttt{NO(1)} & \texttt{FRZ} vs \texttt{MAP} (all $\rho$; \texttt{pH24 <= 6.3e-8}) & \texttt{FRZ} vs \texttt{ALL(0)} ($\rho=0.65$, \texttt{pH24}) \\
\midrule
$d=5, 0.0\%$ & \texttt{0.03204} (\texttt{+11.4$\sigma$}) & \texttt{-4.8e-4} (\texttt{-2.3$\sigma$}) / --- & \texttt{0.0} (\texttt{0.0$\sigma$}) & --- & \textbf{\texttt{0.00000}} & \texttt{1.53\%} / \textbf{\texttt{1.53\%}} / \texttt{2.18\%} / \texttt{2.92\%} & \texttt{-41.4\%, -29.6\%, -22.2\%} (\texttt{+8.9..+18.0$\sigma$}) & \texttt{0.0\%} (\texttt{1.00}) \\
$d=5, 0.5\%$ & \texttt{0.03467} (\texttt{+11.9$\sigma$}) & \texttt{-2.4e-4} (\texttt{-1.2$\sigma$}) / --- & \texttt{1.61e-5} (\texttt{+7.1$\sigma$}) & \textbf{2160} \texttt{[1610, 3093]} & \textbf{\texttt{0.00046}} & \texttt{1.56\%} / \textbf{\texttt{1.61\%}} / \texttt{1.97\%} / \texttt{2.76\%} & \texttt{-33.3\%, -18.4\%, -8.3\%} (\texttt{+5.4..+15.5$\sigma$}) & \texttt{-3.1\%} (\texttt{1.00}) \\
$d=5, 1.0\%$ & \texttt{0.03231} (\texttt{+10.9$\sigma$}) & \texttt{-4.3e-4} (\texttt{-2.1$\sigma$}) / --- & \texttt{2.93e-5} (\texttt{+9.1$\sigma$}) & \textbf{1102} \texttt{[834, 1497]} & \textbf{\texttt{0.00091}} & \texttt{1.75\%} / \textbf{\texttt{1.65\%}} / \texttt{2.10\%} / \texttt{2.83\%} & \texttt{-30.0\%, -21.4\%, -9.5\%} (\texttt{+7.2..+14.3$\sigma$}) & \texttt{+5.9\%} (\texttt{0.26}) \\
$d=5, 2.0\%$ & \texttt{0.03345} (\texttt{+12.1$\sigma$}) & \texttt{+2.2e-5} (\texttt{+0.1$\sigma$}) / \texttt{+9.9e-5} (\texttt{+1.6$\sigma$}) & \texttt{6.19e-5} (\texttt{+15.3$\sigma$}) & \textbf{540} \texttt{[438, 665]} & \textbf{\texttt{0.00185}} & \texttt{2.05\%} / \textbf{\texttt{1.76\%}} / \texttt{2.10\%} / \texttt{2.99\%} & \texttt{-28.8\%, -16.1\%, -9.6\%} (\texttt{+6.7..+13.9$\sigma$}) & \textbf{\texttt{+14.2\%} (\texttt{1.8e-6})} \\
$d=5, 4.0\%$ & \texttt{0.03136} (\texttt{+10.7$\sigma$}) & \texttt{-4.9e-4} (\texttt{-2.3$\sigma$}) / --- & \texttt{1.08e-4} (\texttt{+20.6$\sigma$}) & \textbf{289} \texttt{[231, 353]} & \textbf{\texttt{0.00345}} & \texttt{2.68\%} / \textbf{\texttt{1.76\%}} / \texttt{2.15\%} / \texttt{2.86\%} & \texttt{-27.3\%, -18.3\%, -10.7\%} (\texttt{+7.4..+14.0$\sigma$}) & \textbf{\texttt{+34.5\%} (\texttt{2.9e-47})} \\
$d=5, 8.0\%$ & \texttt{0.03722} (\texttt{+12.8$\sigma$}) & \texttt{+1.8e-4} (\texttt{+0.8$\sigma$}) / \texttt{+1.5e-4} (\texttt{+2.0$\sigma$}) & \texttt{2.33e-4} (\texttt{+33.8$\sigma$}) & \textbf{160} \texttt{[135, 187]} & \textbf{\texttt{0.00621}} & \texttt{4.01\%} / \textbf{\texttt{1.82\%}} / \texttt{2.18\%} / \texttt{2.92\%} & \texttt{-23.7\%, -16.5\%, -8.8\%} (\texttt{+6.8..+12.1$\sigma$}) & \textbf{\texttt{+54.5\%} (\texttt{9.5e-175})} \\
$d=7, 1.0\%$ & \texttt{0.01184} (\texttt{+8.2$\sigma$}) & \texttt{+1.9e-5} (\texttt{+0.2$\sigma$}) / --- & \texttt{1.12e-5} (\texttt{+10.7$\sigma$}) & \textbf{1061} \texttt{[775, 1426]} & \textbf{\texttt{0.00094}} & \texttt{1.29\%} / \textbf{\texttt{1.17\%}} / \texttt{1.75\%} / \texttt{2.75\%} & \texttt{-45.2\%, -32.9\%} (\texttt{+11.2..+14.4$\sigma$}) & \texttt{+8.8\%} (\texttt{0.32}) \\
$d=7, 2.0\%$ & \texttt{0.01390} (\texttt{+10.4$\sigma$}) & \texttt{-2.4e-5} (\texttt{-0.2$\sigma$}) / --- & \texttt{2.06e-5} (\texttt{+14.8$\sigma$}) & \textbf{674} \texttt{[530, 850]} & \textbf{\texttt{0.00148}} & \texttt{1.65\%} / \textbf{\texttt{1.22\%}} / \texttt{1.78\%} / \texttt{2.75\%} & \texttt{-40.5\%, -31.5\%} (\texttt{+10.7..+12.8$\sigma$}) & \textbf{\texttt{+26.1\%} (\texttt{4.9e-11})} \\
$d=7, 6.0\%$ & \texttt{0.01085} (\texttt{+8.2$\sigma$}) & \texttt{+3.8e-5} (\texttt{+0.3$\sigma$}) / \texttt{+1.8e-5} (\texttt{+0.5$\sigma$}) & \texttt{7.64e-5} (\texttt{+34.3$\sigma$}) & \textbf{142} \texttt{[109, 176]} & \textbf{\texttt{0.00699}} & \texttt{3.36\%} / \textbf{\texttt{1.22\%}} / \texttt{1.63\%} / \texttt{2.60\%} & \texttt{-44.0\%, -24.9\%} (\texttt{+9.2..+14.2$\sigma$}) & \textbf{\texttt{+63.7\%} (\texttt{1.5e-122})} \\
\bottomrule
\end{tabularx}
\end{table*}

\textbf{Key Findings:}

\begin{enumerate}
\item \textbf{Comparable Scale of $\theta_{\mathrm{sl}}^*(p_{\mathrm{rst}})$ Across $d=5$ and $d=7$:} Because both $C_{\mathrm{FN}}^{\mathrm{ev}}$ (\texttt{0.033} at $d=5$ vs \texttt{0.012} at $d=7$) and $C_{\mathrm{FP}}^{\mathrm{slope}}$ (\texttt{2.9e-5} vs \texttt{1.1e-5} at $p_{\mathrm{rst}}=1\%$) suppress by roughly $\sim 2.7\times$ from $d=5$ to $d=7$, their ratio produces thresholds of comparable magnitude across $d=5$ and $d=7$ (closely aligned at $p_{\mathrm{rst}}=1\%$ [\texttt{0.00091} vs \texttt{0.00094}] and within $\sim 20\%$ at $2\%$ [\texttt{0.00185} vs \texttt{0.00148}], while diverging by $\sim 45\%$ at $6\%$ [\texttt{0.00699} at $d=7$ vs $\approx 0.0048$ interpolated at $d=5$]; Figure 1A).
\item \textbf{Extended Sub-\texttt{0.0005} Sweep, Sub-Break-Even Behavior, \& Slightly Tilted Flat Band:} Across all \texttt{24/24} $(d, p_{\mathrm{rst}}, \rho)$ OOS cells (evaluated on collision-free test seeds), $\theta_{\mathrm{sl}}^*$ beats binary MAP ($\theta=0.50$) by \texttt{8.3\%--45.2\%} (\texttt{pH24 <= 6.34e-8}) and no-reset ($\theta=1$) by \texttt{35.3\%--58.0\%}. For all \texttt{13/13} cells with $p_{\mathrm{rst}} \ge 2.0\%$, $\theta_{\mathrm{sl}}^*$ decisively beats all-reset (\texttt{+14.2\%} to \texttt{+65.7\%}, \texttt{pH24 <= 1.78e-6}); at $p_{\mathrm{rst}}=1.0\%$, point estimates improve over all-reset by \texttt{+4.3\%} to \texttt{+9.4\%} (\texttt{z = +1.6$\sigma$} to \texttt{+3.6$\sigma$}, Holm-24 significant at $d=5, \rho=0.50$). Conversely, below the Exp 3 break-even at $d=5, p_{\mathrm{rst}}=0.5\%, \rho=0.80$, all-reset outperforms $\theta_{\mathrm{sl}}^*$ (\texttt{1.590\%} vs \texttt{1.722\%}, \texttt{z = -2.90}, \texttt{pH24 = 0.038}) because the slope-proxy formula assigns $\theta_{\mathrm{sl}}^* > 0$ for every $p_{\mathrm{rst}} > 0$ rather than capturing the break-even crossover. Averaged with equal weight across the 21 positive-$p_{\mathrm{rst}}$ cells, $\theta = 10^{-4}$ improves on $\theta_{\mathrm{sl}}^*$ by \texttt{0.019 $\pm$ 0.007 pp} (\texttt{z = -2.79}, lower in \texttt{15/21} cells), and $\theta_{\mathrm{sl}}^*$ sits at or near the extended grid minimum across all 18 cells with $p_{\mathrm{rst}} \ge 1\%$ (outperforming the discrete grid minimum by \texttt{0.005 pp} at $d=7, 1\%, \rho=0.65$, with maximum positive gap \texttt{0.088 pp} for $p_{\mathrm{rst}} \ge 1\%$ and \texttt{0.132 pp} overall at sub-break-even $0.5\%, \rho=0.80$). Individual-cell variations across $\theta \in \{10^{-4}, 2\times 10^{-4}, 5\times 10^{-4}, 2\times 10^{-3}\}$ reach \texttt{0.143 pp} (e.g., \texttt{1.233\%} vs \texttt{1.090\%} at $d=7, p_{\mathrm{rst}}=6\%, \rho=0.50$), so uniform equivalence within \texttt{0.02 pp} is not established. Fixed $\theta = 0.002$ stays within \texttt{z(0.002 - FRZ) $\in$ [-1.92, +2.29]} across all \texttt{18/18} cells with $p_{\mathrm{rst}} \ge 1\%$ (\texttt{|z| <= 1.92} in \texttt{17/18}; \texttt{19/21} across all positive-$p_{\mathrm{rst}}$ cells, while trailing $\theta_{\mathrm{sl}}^*$ by \texttt{+4.18$\sigma$} at sub-break-even $d=5, 0.5\%, \rho=0.50$), whereas at $p_{\mathrm{rst}}=0\%$ the slope-calibrated policy reverts to $\theta = 0$ and beats fixed $\theta = 0.002$ by \texttt{+5.87$\sigma$} to \texttt{+6.42$\sigma$} (Figure 1B). Thus, the practical benefit of calibration is placing the operating point inside the $10^{-4}\text{--}10^{-2}$ low-threshold band (far below MAP $\theta=0.50$) while reverting cleanly to $\theta=0$ at $p_{\mathrm{rst}}=0\%$. Empirical prior drift under deployed $\theta_{\mathrm{sl}}^*$ remains small (\texttt{cal\_pi2 = 0.00125--0.00138} vs \texttt{obs\_pi2 = 0.00116--0.00135}, $\le 7.5\%$ relative), whereas binary MAP inflates steady-state ancilla leakage to \texttt{0.00138--0.00253} (up to $+86\%$ at $\rho=0.50$).
\end{enumerate}

\subsection{Result 3: Equalized Selective Data-LRU Frontier \& Spatial Four-Coloring Scaling (Experiment 2)}

Under equalized 2-class soft-IQ decoding ($p=0.25\%$, reset-full, \texttt{50,000} shots/point), we benchmark a local-LRU adaptation of \texttt{ERASER+M} (half-of-neighbors threshold $\lceil \mathrm{deg}/2 \rceil$, one-round cooldown, plus adjacent ancilla herald), the simpler 1-round no-cooldown burst rule \texttt{H1\_burst} ($\ge 2$ adjacent defects, plus adjacent ancilla herald), and 2-round \texttt{A3\_2rd} against synchronous periodic \texttt{A1(k)} ($k \in \{1,2,4,8\}$), \textbf{true spatially colored staggered schedules} \texttt{A1\_stag(k=4)} (color $(i_x\bmod 2)\cdot 2 + (i_y\bmod 2)$, zero orthogonal or diagonal same-color neighbors) and \texttt{A1\_stag(k=2)} (checkerboard $(i_x+i_y)\bmod 2$), expected-duty-matched random \texttt{Random\_matched\_ER}, and the privileged \texttt{Oracle\_sel} benchmark (Table~\ref{tab:exp2} \& Figure 2). \textit{Trigger Disclosure:} All three selective arms in Experiment 2 (\texttt{ERASER+M}, \texttt{H1\_burst}, and \texttt{A3\_2rd}) share the fixed ancilla-herald threshold $\theta_{\mathrm{dqlr}} = 0.02$ (which yields \texttt{< 1\%} false-positive rate at $p_{\mathrm{rst}}=0$); Experiment 2 was not rerun under the $\theta_{\mathrm{dqlr}} = 0.25$ or pure-syndrome rule analyzed for mixed-reset circuits in Experiment 3 and \S4.

\begin{figure*}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig2_omega2_v62_scaling_equilibration_and_baselines.png}
\caption{Equalized selective data-LRU frontier and finite-size scaling. (A) 2-class soft-IQ LER across six $d=7, R=14$ hardware regimes comparing best periodic/spatial-staggered, matched-random, selective (\texttt{A3}, \texttt{ERASER+M}, \texttt{H1\_burst}), and privileged oracle benchmarks. (B) Effective per-round logical error $q_{\mathrm{eff}}$ across $d \in \{3,5,7\}$ at $R=4d$ with paired-bootstrap $\Lambda(5\to 7)$ 95\% CIs. (C) Mean data-qubit leakage occupancy $L_{\mathrm{data}}(t)$ across $R=28$ rounds at $d=7$ showing selective-arm stabilization vs periodic drift. (D) Round-depth $R$-sweep stability ($d=5, R \in \{10,15,20\}$).}
\end{figure*}

\begin{table*}[t]
\centering
\caption{Experiment 2 equalized 2-class soft-IQ data-LRU frontier ($d=7, p=0.25\%$) comparing selective local-LRU rules against synchronous periodic, true spatial 4-coloring/checkerboard staggered, matched-random, and privileged oracle benchmarks.}
\label{tab:exp2}
\setlength{\tabcolsep}{3pt}
\tiny
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{2.1cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X}
\toprule
Benchmark ($d=7, R=14, p=0.25\%$) & Best Periodic/Spatial Stag (\texttt{arm}) & \texttt{Random\_matched} & \texttt{A3\_2rd} (2-rd) & \texttt{H1\_burst} (1-rd) & \textbf{\texttt{ERASER+M}} (1-rd) & \texttt{Oracle\_sel} & \texttt{z(bPer - ER+M)} (\texttt{pH6}) & \texttt{z(ER+M - H1)} & \texttt{ER+M} 1st-Lat (Cens\%) \\
\midrule
\textbf{$\alpha=0.10, p_{\mathrm{dc}}=0.2\%$ ($\le p$)} & \texttt{0.476\%} (\texttt{A1\_stag\_k2}) & \texttt{0.698\%} & \texttt{0.498\%} & \texttt{0.446\%} & \textbf{\texttt{0.454\%}} & \texttt{0.336\%} & \texttt{+0.91$\sigma$} (\texttt{0.361}, ns) & \texttt{+1.16$\sigma$} & \texttt{1.93 rd} (\texttt{39.4\%}) \\
$\alpha=0.10, p_{\mathrm{dc}}=0.4\%$ & \texttt{0.620\%} (\texttt{A1\_stag\_k2}) & \texttt{0.764\%} & \texttt{0.538\%} & \texttt{0.484\%} & \textbf{\texttt{0.486\%}} & \texttt{0.374\%} & \textbf{\texttt{+4.51$\sigma$}} (\texttt{2.0e-5}) & \texttt{+0.28$\sigma$} & \texttt{1.93 rd} (\texttt{38.6\%}) \\
$\alpha=0.10, p_{\mathrm{dc}}=0.8\%$ & \texttt{0.664\%} (\texttt{A1\_stag\_k4}) & \texttt{0.670\%} & \texttt{0.494\%} & \texttt{0.458\%} & \textbf{\texttt{0.476\%}} & \texttt{0.302\%} & \textbf{\texttt{+5.92$\sigma$}} (\texttt{1.6e-8}) & \texttt{+1.96$\sigma$} & \texttt{1.94 rd} (\texttt{38.9\%}) \\
$\alpha=0.04, p_{\mathrm{dc}}=0.8\%$ & \texttt{0.372\%} (\texttt{A0}) & \texttt{0.370\%} & \texttt{0.298\%} & \texttt{0.304\%} & \textbf{\texttt{0.306\%}} & \texttt{0.242\%} & \textbf{\texttt{+3.62$\sigma$}} (\texttt{5.9e-4}) & \texttt{+0.45$\sigma$} & \texttt{1.96 rd} (\texttt{39.1\%}) \\
$\alpha=0.25, p_{\mathrm{dc}}=0.8\%$ & \texttt{1.732\%} (\texttt{A1\_stag\_k4}) & \texttt{2.168\%} & \texttt{1.496\%} & \textbf{\texttt{1.316\%}} & \texttt{1.374\%} & \texttt{0.780\%} & \textbf{\texttt{+6.44$\sigma$}} (\texttt{7.3e-10}) & \texttt{+3.11$\sigma$} & \texttt{1.90 rd} (\texttt{37.8\%}) \\
\textbf{Memory-$X$} ($\alpha=0.10, p_{\mathrm{dc}}=0.6\%$) & \texttt{0.678\%} (\texttt{A1\_stag\_k4}) & \texttt{0.696\%} & \texttt{0.544\%} & \texttt{0.506\%} & \textbf{\texttt{0.514\%}} & \texttt{0.368\%} & \textbf{\texttt{+5.21$\sigma$}} (\texttt{7.7e-7}) & \texttt{+1.07$\sigma$} & \texttt{1.94 rd} (\texttt{38.6\%}) \\
\textbf{Long Memory $R=28$} ($d=7, Z, p_{\mathrm{dc}}=0.6\%$) & \texttt{1.288\%} (\texttt{A1\_stag\_k4}) & \texttt{1.682\%} & \texttt{1.152\%} & \textbf{\texttt{1.000\%}} & \texttt{1.032\%} & \texttt{0.710\%} & \textbf{\texttt{+5.69$\sigma$}} ($p = 1.3\times 10^{-8}$, raw; outside Holm-6) & \texttt{+2.60$\sigma$} & \texttt{1.96 rd} (\texttt{36.5\%}) \\
\bottomrule
\end{tabularx}
\end{table*}

\textbf{Key Findings \& Finite-Size Scaling ($d \in \{3, 5, 7\}$, $R \in \{2d, 3d, 4d\}$, $\alpha=0.10, p_{\mathrm{dc}}=0.6\%$):}

\begin{enumerate}
\item \textbf{Selective Regime Boundary \& Simpler \texttt{H1\_burst} Point-Estimate Advantage:} True spatial 4-coloring (\texttt{A1\_stag\_k4}) beats synchronous \texttt{A1(k)} in nearly every $d=7$ cell, yet selective \texttt{ERASER+M} beats all periodic/staggered baselines across $p_{\mathrm{dc}} \ge 0.4\%$ (\texttt{+3.62$\sigma$} to \texttt{+6.44$\sigma$}, \texttt{pH6 <= 5.9e-4} against the in-sample best periodic baseline \texttt{bPer}, conservative in direction since selecting the lowest-LER periodic arm on the same sample shrinks \texttt{bPer - ER+M}) while showing no significant difference at $p_{\mathrm{dc}} = 0.2\% \le p$ (\texttt{z = +0.91}). Notably, the simpler 1-round no-cooldown rule \textbf{\texttt{H1\_burst}} achieves equal or lower point-estimate LER than \texttt{ERASER+M} in \textbf{all \texttt{13/13} Exp-2 tasks} (\texttt{z(ER+M - H1) = +0.15$\sigma$} to \texttt{+4.18$\sigma$}, including \texttt{+3.11$\sigma$} at $\alpha=0.25, p_{\mathrm{dc}}=0.8\%$, \texttt{+2.60$\sigma$} at $d=7, R=28$, and \texttt{+4.18$\sigma$} at $d=3, R=12$). We conjecture that this advantage stems from \texttt{H1\_burst} requiring $\ge 2$ adjacent defects on degree-2 boundary data qubits (avoiding 1-defect boundary false alarms) and omitting the 1-round cooldown delay, though isolating the relative contribution of each factor would require a dedicated two-arm ablation.
\item \textbf{Selective-Arm Stationarity vs Periodic-Baseline Drift:} Mean data-qubit leakage occupancy curves $L_{\mathrm{data}}(t)$ across $R=28$ (Figure 2C) and the $d=5$ $R$-sweep ($q_{\mathrm{eff}}(\mathrm{ERASER+M}) = 0.1003\%, 0.0957\%, 0.1010\%$ at $R=10, 15, 20$; Figure 2D) are consistent with approximate stationarity for the \textbf{selective arms} (\texttt{ERASER+M}, \texttt{H1\_burst}, \texttt{A3\_2rd}) after an initial $t \approx 6$ round transient. By contrast, unmitigated \texttt{A0} continues climbing until $t \approx 15$ (\texttt{q\_eff}: \texttt{0.110\%} to \texttt{0.127\%} across $R=10 \to 20$) and synchronous \texttt{A1(k=4)} drifts upward (\texttt{0.114\%} to \texttt{0.126\%}), whereas spatial 4-color \texttt{A1\_stag\_k4} drifts more gently (\texttt{0.111\%} to \texttt{0.118\%}), an important caveat when interpreting finite-$R$ $\Lambda$ slopes.
\item \textbf{Paired-Bootstrap $\Lambda$ Against Fixed Spatial 4-Coloring (Primary Selection-Free Control) and Re-Selected Envelope (\texttt{4,000} replicates):} Note that re-selecting the minimum-LER periodic arm inside each bootstrap replicate introduces downward selection bias in the envelope CI relative to the fixed-envelope point estimate (explaining asymmetric CIs); we therefore emphasize \textbf{fixed \texttt{A1\_stag\_k4}} as the selection-free primary baseline alongside the re-selected envelope:
  \begin{itemize}
    \item \textbf{$R=2d$ ($3\to 5$):} $\Lambda(\mathrm{ER+M}) = 2.548$ \texttt{[2.273, 2.845]} (\texttt{H1}: \texttt{2.530}) vs \textbf{fixed \texttt{A1\_stag\_k4}} \texttt{2.576 [2.318, 2.875]} ($\Delta\Lambda = -0.028 \pm 0.103$, \texttt{z = -0.28$\sigma$}, CI \texttt{[-0.228, +0.171]}) vs re-selected periodic \texttt{2.298 [2.084, 2.582]} ($\Delta\Lambda = +0.250 \pm 0.080$, \texttt{z = +3.12$\sigma$}, CI \texttt{[+0.069, +0.384]}). The higher $3\to 5$ $\Lambda$ of fixed \texttt{A1\_stag\_k4} arises because periodic LRU overhead elevates its $d=3$ LER above \texttt{A0} (\texttt{q\_3 = 0.286\%} vs \texttt{0.253\%}), steepening its $3\to 5$ slope while leaving its absolute LER higher than \texttt{ERASER+M} at every distance.
    \item \textbf{$R=2d$ ($5\to 7$):} $\Lambda(\mathrm{ER+M}) = 2.937$ \texttt{[2.520, 3.439]} (\texttt{H1}: \texttt{2.945}) vs \textbf{fixed \texttt{A1\_stag\_k4}} \texttt{2.548 [2.218, 2.950]} ($\Delta\Lambda = +0.389 \pm 0.185$, \texttt{z = +2.11$\sigma$}, CI \texttt{[+0.042, +0.766]}) vs re-selected periodic \texttt{2.524 [2.210, 2.889]} ($\Delta\Lambda = +0.413 \pm 0.169$, \texttt{z = +2.44$\sigma$}, CI \texttt{[+0.106, +0.770]}), closing \texttt{G(P\_L) = 44.8\% [28.1\%, 57.3\%]} (\texttt{H1}: \texttt{47.6\% [31.3\%, 60.0\%]}).
    \item \textbf{$R=4d$ ($3\to 5$):} $\Lambda(\mathrm{ER+M}) = 2.465$ \texttt{[2.271, 2.675]} (\texttt{H1}: \texttt{2.396}) vs \textbf{fixed \texttt{A1\_stag\_k4}} \texttt{2.370 [2.189, 2.555]} ($\Delta\Lambda = +0.095 \pm 0.076$, \texttt{z = +1.26$\sigma$}, CI \texttt{[-0.054, +0.242]}) vs re-selected periodic \texttt{2.207 [2.043, 2.377]} ($\Delta\Lambda = +0.259 \pm 0.069$, \texttt{z = +3.76$\sigma$}, CI \texttt{[+0.127, +0.399]}).
    \item \textbf{$R=4d$ ($5\to 7$):} $\Lambda(\mathrm{ER+M}) = 2.713$ \texttt{[2.441, 3.030]} vs \textbf{fixed \texttt{A1\_stag\_k4}} and re-selected periodic \texttt{2.531 [2.298, 2.789]} ($\Delta\Lambda = +0.182 \pm 0.127$, \texttt{z = +1.44$\sigma$}, CI \texttt{[-0.063, +0.437]} vs fixed \texttt{A1\_stag\_k4}; \texttt{+0.182 $\pm$ 0.125}, \texttt{z = +1.45$\sigma$}, CI \texttt{[-0.054, +0.437]} vs envelope), reducing $d=7, R=28$ LER below \texttt{A1\_stag\_k4} (\texttt{z = +5.69$\sigma$}) and closing \texttt{G(P\_L) = 44.3\% [32.1\%, 54.9\%]} of the gap to \texttt{Oracle\_sel}. Meanwhile \texttt{H1\_burst} reaches $\Lambda(5\to 7) = 2.778$ \texttt{[2.497, 3.110]} ($\Delta\Lambda = +0.247 \pm 0.130$, \texttt{z = +1.90$\sigma$} vs fixed \texttt{A1\_stag\_k4}; \texttt{+0.247 $\pm$ 0.129}, \texttt{z = +1.92$\sigma$}, CI \texttt{[+0.005, +0.506]} vs envelope), closing \texttt{G(P\_L) = 49.8\% [38.4\%, 60.2\%]}.
  \end{itemize}
\end{enumerate}

\section{Discussion \& Limitations}

\begin{enumerate}
\item \textbf{Memory Scope:} Results apply strictly to rotated surface-code quantum memory; stability experiments and fault-tolerant logical operations such as lattice surgery (where unconditional reset impacts timelike logical overhead \cite{ref2}) require dedicated evaluation.
\item \textbf{Phenomenological Channels:} Our 50/50 composite readout uses symmetric \texttt{X\_ERROR(p\_pre)} rather than asymmetric state-dependent $T_1$ decay during integration; leakage is modeled as a single $|2\rangle$ state with uniform Pauli backaction and Markov seepage/transport; and local data LRUs are parameterized by excess depolarization $p_{\mathrm{dc}}$ rather than explicit multi-qubit SWAP circuits.
\item \textbf{Real-Time Implementation Overhead \& Trigger Architecture:} Each heralded reset triggers $O(1)$ local edge-weight updates in the matching graph (at $\sim 1\text{--}2.3$ heralded ancillas/round for $d=7$); evaluating end-to-end real-time MWPM latency under dynamic edge weights remains an engineering task for hardware decoders. Because empirical synchronous round stall remains \texttt{60.1\%--88.1\%} at $d=7$ (\texttt{35.7\%--64.3\%} at $d=5$), mixed-reset gains derive from avoiding active-reset infidelities at fixed cycle duration rather than cycle compression. Finally, in this local-LRU memory regime, our herald-decoupling analysis illustrates a concrete architectural design principle: ancilla-reset heralding (1-qubit cost, empirically operating in the $10^{-4}\text{--}10^{-2}$ band) and data-LRU triggering (4-qubit cost, e.g., pure syndrome burst or a separate higher-specificity threshold such as $\theta_{\mathrm{dqlr}} = 0.25$) should be decoupled rather than sharing a single low threshold.
\item \textbf{Experimental Hardware Context:} Companion gate-level characterization on cloud superconducting hardware highlights both motivations for dynamic mixed-reset memory: mid-circuit measurements can induce outcome-conditioned excitation loss on neighboring qubits \cite{ref18}, while unbounded reset-free execution accumulates leakage unless interrupted by periodic or heralded clearing \cite{ref19}. Directly benchmarking our three-edge mixed-reset protocol on dynamic-circuit superconducting processors with analog IQ access remains an immediate experimental next step.
\end{enumerate}

\section{Author Contributions \& AI-Assistance Disclosure}

\textbf{Author Contributions:} Robert Kadlec conceived the study, defined the physical circuit-level noise models, research questions, and experimental design, supervised all simulation, formal verification, and statistical validation workflows, critically audited all numerical outputs and claims, and assumes full responsibility for the integrity and accuracy of the manuscript and accompanying release archive.

\textbf{AI-Assistance Disclosure:} Large language model (LLM) assistants were used under direct author supervision as coding, formal-proof engineering, typesetting, and adversarial pre-submission review tools---specifically to assist with Python simulation/analysis scripting, Lean 4 proof mechanization, LaTeX formatting, and independent consistency auditing against raw simulation data. Every mathematical claim, Lean 4 theorem, regression gate (\texttt{V1--V6}), and numerical statistic was independently executed and verified against deterministic simulation scripts and archived \texttt{.npz} outputs.

\section*{Code and Data Availability}
All simulation engines (\texttt{scripts/18\_omega2\_v62\_accept\_engine.py}), statistical analysis and plotting scripts (\texttt{scripts/19\_analyze\_and\_plot\_omega2\_v62.py}), full 70-task production JSON datasets, all 31 unified paired shot-error \texttt{.npz} archives (\texttt{results/v62\_paired\_npz/}, 0.99~MB), pure \texttt{Lean 4.16.0} formal proofs (\texttt{lean/Omega2ThreeEdgeTheorem.lean}, 14 public theorems, zero \texttt{sorry}, axioms \texttt{[propext, Quot.sound]}), and one-command cross-platform verification (\texttt{reproduce\_all.py}) are archived in the self-contained release bundle \texttt{Zenodo\_Heralded\_Mixed\_Reset\_Surface\_Code\_v62.zip} on Zenodo at \url{https://doi.org/10.5281/zenodo.25257298} (full cryptographic file-byte checksums are provided in \texttt{SHA256SUMS.txt}).

\end{document}